\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\dd}{\,d}
\newcommand{\HH}{\mathcal H}
\newcommand{\DD}{\mathcal D}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\definecolor{edgecolor}{RGB}{25,91,105}

\newcommand{\NoteTitle}{Local volume minimality of Meissner's bodies}
\newcommand{\NoteCurator}{Andriy Prymak}
\newcommand{\NoteDate}{November 27, 2026}

\newcommand{\NoteAITools}{\textit{ChatGPT (OpenAI), November~2026}}
\newcommand{\NoteOrigin}{%
  The main proof arguments and exposition were primarily generated using
  \NoteAITools{}, with discussion and prompts by \NoteCurator{}.
  \NoteCurator{} curates this note but does not claim authorship
  of its mathematical results.}
\newcommand{\NoteContext}{%
 The argument uses
  the quadratic support-function formula for volume of Anciaux and
  Guilfoyle~\cite{AG2011}. Sources of the proof ingredients are credited
  in the text.}
\newcommand{\NoteVerification}{%
  The mathematical claims and proofs in this note have not been verified
  by the curator. No formal verification or independent peer review
  is claimed.}

\title[Local minimality of Meissner's bodies]{Local volume minimality of Meissner's bodies}
\makeatletter
\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}
\makeatother

\date{\NoteDate}
\thanks{\textbf{Origin and curation.} \NoteOrigin{} \NoteContext}
\thanks{\textbf{Verification: not verified.} \NoteVerification}

\hypersetup{
  pdftitle={\NoteTitle},
  pdfauthor={},
  pdfsubject={AI-originated mathematical note; curated by Andriy Prymak; not verified},
  pdfkeywords={bodies of constant width, Blaschke-Lebesgue problem, Meissner bodies, local volume minimality, stability, support functions}
}

\begin{document}
\begin{abstract}
Let $M\subset\R^3$ be either of the two Meissner bodies of constant
width one. We prove that there exist $c,\varepsilon>0$ such that
\[
 \vol(K)-\vol(M)\ge c\,\delta(K,M)^{3/2}
\]
for every body $K$ of constant width one with
$\delta(K,M)<\varepsilon$, where $\delta$ is the Hausdorff distance
modulo rigid motions. Thus each Meissner body is a strict local
minimizer of volume in the full class of bodies of constant width.
The exponent $3/2$ is sharp. The proof uses a normalization by six
support values, one-dimensional inequalities on the sphere, and an
estimate of the gradient term in the quadratic formula for volume.
Sharpness is obtained by changing the retained arc in one short pair
of dual edges.
\end{abstract}
\maketitle

\section{Introduction and main results}

A convex body in $\R^3$ is a compact convex set with nonempty interior.
It has constant width $w$ if its orthogonal projection onto every line
has length $w$. The Blaschke--Lebesgue problem asks for the smallest
volume of a body of a prescribed constant width and for a
characterization of the minimizers. In the plane, the Reuleaux
triangle is the unique minimizer, up to congruence; see
Blaschke~\cite{Blaschke1915} and Lebesgue~\cite{Lebesgue1914}.
For background on bodies of constant width, we refer to
\cite{MMO2019}.

In three dimensions, the conjectured minimizers are the two bodies
constructed by Meissner and Schilling~\cite{MeissnerSchilling1912}.
Start with a regular tetrahedron of edge length one and intersect
the four unit balls centered at its vertices. The resulting Reuleaux
tetrahedron has three pairs of opposite circular edges. Retain one
edge from each pair and intersect further with the unit balls
centered at all points of the three retained edges. This gives a
body of constant width one. Up to congruence, the retained edges
either meet at one vertex or form a triangle; see
Figure~\ref{fig:choices}. We call the resulting bodies
\emph{Meissner's bodies}, or \emph{Meissner tetrahedra}.
Both have volume
\begin{equation}\label{eq:VM}
 V_M=\pi\left(\frac23-\frac{\sqrt3}{4}\arccos\frac13\right)
       =0.419860045965\ldots.
\end{equation}
Their global minimality was conjectured by Bonnesen and
Fenchel~\cite{BonnesenFenchel1934}. For the history of the
construction, see Kawohl and Weber~\cite{KawohlWeber2011};
a detailed treatment of the construction and~\eqref{eq:VM}
is given by Hynd~\cite{HyndDensity2024}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05,font=\small,line cap=round]
 \begin{scope}[xshift=-2.7cm]
  \coordinate (a) at (0,1.6);
  \coordinate (b) at (-1.15,-.5);
  \coordinate (c) at (1.15,-.5);
  \coordinate (d) at (.12,.15);
  \draw[gray,dashed] (b)--(c)--(d)--(b);
  \draw[edgecolor,very thick] (a)--(b) (a)--(c) (a)--(d);
  \foreach \p in {a,b,c,d} \fill (\p) circle (1.6pt);
  \node[above] at (a) {$v_1$};
  \node[left] at (b) {$v_2$};
  \node[right] at (c) {$v_3$};
  \node[right] at (d) {$v_4$};
  \node at (0,-.95) {three retained edges at a vertex};
 \end{scope}
 \begin{scope}[xshift=2.7cm]
  \coordinate (a) at (0,1.6);
  \coordinate (b) at (-1.15,-.5);
  \coordinate (c) at (1.15,-.5);
  \coordinate (d) at (.12,.15);
  \draw[gray,dashed] (a)--(b) (a)--(c) (a)--(d);
  \draw[edgecolor,very thick] (b)--(c)--(d)--(b);
  \foreach \p in {a,b,c,d} \fill (\p) circle (1.6pt);
  \node[above] at (a) {$v_1$};
  \node[left] at (b) {$v_2$};
  \node[right] at (c) {$v_3$};
  \node[right] at (d) {$v_4$};
  \node at (0,-.95) {three retained edges in a triangle};
 \end{scope}
\end{tikzpicture}
\caption{The two choices of retained edges, represented by their
chords in the generating tetrahedron. The corresponding circular
edges are retained in the Meissner body; the other three edges are
replaced by spindle surfaces.}
\label{fig:choices}
\end{figure}

Several necessary conditions and restricted minimization results
are known. Bayen, Lachand-Robert and Oudet~\cite{BLO2007}
gave an analytic parametrization using the median surface and
obtained necessary optimality conditions. Anciaux and
Guilfoyle~\cite{AG2011} proved that the smooth parts of the boundary
of a local volume minimizer have their smaller principal curvature
equal to the reciprocal of the width. Meissner's bodies satisfy
this condition, as does the tetrahedrally symmetric body $U_3$
constructed by Arman, Bondarenko, Prymak and
Radchenko~\cite{ABPR2025}. We use the quadratic
support-function formula for volume from~\cite{AG2011}.

There is substantial numerical evidence for the Meissner
conjecture. Oudet~\cite{Oudet2013} studied optimization under a
width constraint. Antunes and Bogosel~\cite{AntunesBogosel2022}
used spherical harmonic approximations of support functions and
obtained both Meissner bodies from numerical minimization.
These computations motivate a comparison which is uniform over
all sufficiently small perturbations.

Meissner polyhedra give another approach to the problem.
Montejano and Rold\'an-Pensado~\cite{MontejanoRoldan2017}
introduced a construction generalizing the Meissner tetrahedra.
Hynd~\cite{HyndDensity2024} proved their density in the class of
bodies of constant width. Bogosel~\cite{Bogosel2026}
expressed their volume in terms of the lengths of dual edges and
proved minimality of Meissner tetrahedra among Meissner pyramids.
More recently, Bogosel~\cite{BogoselDangling2026} showed that
deleting a dangling point (one having exactly two diametric
neighbors) from an extremal generating set cannot
increase the least surface area among its Meissner completions.
For fixed width, surface area and volume are related by Blaschke's
formula, so the same comparison holds for volume.

A related result is the extremality of Meissner's bodies under
Minkowski addition, proved by Moreno and
Schneider~\cite{MorenoSchneider2012}. Hynd~\cite{HyndExtreme2026}
proved that every Meissner polyhedron is extreme. Here extremality
means that the body cannot be written as a nontrivial Minkowski
convex combination of other bodies of the same constant width,
apart from translations. The local volume comparison below
concerns an entire Hausdorff neighborhood in the full class.

For convex bodies $K,L$, let $d_H(K,L)$ denote the Hausdorff
distance, and put
\begin{equation}\label{eq:delta}
 \delta(K,L)=\inf_{Q\in O(3),\,a\in\R^3}d_H(K,QL+a).
\end{equation}
Here and throughout, all bodies have constant width one, unless
another width is specified.

\begin{theorem}\label{thm:main}
Let $M$ be either Meissner body. There exist $c,\varepsilon>0$
such that every body $K\subset\R^3$ of constant width one with
$\delta(K,M)<\varepsilon$ satisfies
\begin{equation}\label{eq:main}
 \vol(K)-V_M\ge c\,\delta(K,M)^{3/2}.
\end{equation}
In particular, $M$ is a strict local volume minimizer modulo
rigid motions.
\end{theorem}

The competing body may have an arbitrary boundary and need not
contain any of the four vertices of the generating tetrahedron.
The constants in Theorem~\ref{thm:main} are not evaluated here.
For a body $K$ of constant width $w>0$, scaling gives
$\vol(K)-w^3V_M\ge c w^{3/2}\delta(K,wM)^{3/2}$ when
$\delta(K,wM)<\varepsilon w$.

\begin{theorem}\label{thm:sharp}
For either Meissner body $M$, there is a family of bodies $K_t$ of
constant width one, $0<t<t_0$, such that
\begin{equation}\label{eq:sharp}
 \delta(K_t,M)\asymp t^2,\qquad
 \vol(K_t)-V_M\asymp t^3.
\end{equation}
Consequently, the exponent $3/2$ in~\eqref{eq:main} cannot be
replaced by any smaller exponent.
\end{theorem}

The notation $a\asymp b$ means that $c b\le a\le C b$ for
positive constants independent of $t$. More generally, $c,C$
will denote positive constants depending only on the fixed
Meissner body and its fixed coordinate regions. Their values
may change at different occurrences.

\subsection*{Outline of the proof}
Write $h_K$ and $h_M$ for the support functions restricted to
the unit sphere. A small rigid motion makes their values agree
in the twelve directed edge directions of the generating
tetrahedron. Only six conditions are independent. In this
placement, $g=h_M-h_K$ is nonnegative on four fixed spherical
triangles and nonpositive on their antipodes.

The remaining six spherical squares occur in three antipodal
pairs. On one square from each pair, the support function of $M$
has a particularly simple description: in a middle band it is
supported on a retained circular edge, and in the two outer bands
it is supported on unit spherical faces. Along meridians,
the inequalities for $g$ therefore change from
$g''+g\le0$ to $g''+g\ge0$.

The volume difference is an exact quadratic expression. We write
its linear part as $L(g)$, put
$N=\tfrac12\norm{g}_{L^1(\Sph)}$, and define a nonnegative
quantity $J(g)$ measuring the deviation from sine interpolation
across the middle bands. The two principal estimates are
\[
 L(g)\ge J(g),\qquad L(g)\ge cN,
 \qquad
 \int_{\HH}|\nabla g|^2\dd\sigma
       \le J(g)+C\sqrt{\norm{g}_\infty}\,N.
\]
Here $\HH$ contains one region from each antipodal pair.
The last estimate absorbs the negative gradient term, whose
coefficient in the volume formula is $1/2$. This yields a positive
lower bound by $N$ when $g$ is small.

Concavity along the meridians and the bound
$\norm{\nabla g}_\infty\le C\sqrt{\norm{g}_\infty}$ then give
$N\ge c\norm{g}_\infty^{3/2}$. Finally, we switch the choice of
retained edge in one short dual pair. The resulting support
change has order $t^2$, while the volume excess has order $t^3$.
The normalization argument also shows that allowing rigid motions
does not change the order of this distance.

\section{Support functions and normalization}\label{sec:prelim}

Let
\[
 H_K(x)=\max_{y\in K}x\cdot y,\qquad
 h_K=H_K|_{\Sph}.
\]
We use $\nabla$, $\nabla^2$ and $\Delta$ for the gradient, covariant
Hessian and Laplacian on $\Sph$, and $\sigma$ for its area measure.
The norm of a symmetric matrix is its operator norm.
The constant width condition is
\begin{equation}\label{eq:width}
 h_K(u)+h_K(-u)=1,\qquad u\in\Sph,
\end{equation}
and
\begin{equation}\label{eq:hausdorff}
 d_H(K,L)=\norm{h_K-h_L}_\infty.
\end{equation}
We recall the support-function facts needed in the proof.

\begin{lemma}\label{lem:support}
For a body of constant width one, $h=h_K$ is of class $C^{1,1}$
and its radius matrix
\[
 R_h=\nabla^2h+hI
\]
satisfies $0\le R_h\le I$ almost everywhere. After identifying
antipodal tangent spaces, $R_h(u)+R_h(-u)=I$. Moreover,
\begin{equation}\label{eq:volume}
 \vol(K)=\frac\pi6+\frac12\int_{\Sph}
       \left((h-\tfrac12)^2-\frac12|\nabla h|^2\right)\dd\sigma.
\end{equation}
If $g$ is the difference of two such support functions and
$\eta=\norm g_\infty\le1$, then
\begin{equation}\label{eq:hessian-gradient}
 \norm{\nabla^2g}_\infty\le1+\eta\le2,\qquad
 \norm{\nabla g}_\infty\le\sqrt{8\eta}.
\end{equation}
\end{lemma}

\begin{proof}
The regularity is classical; see Howard~\cite{Howard2006}.
One way to see it directly is to use the homogeneous identity
$H_K(x)+H_K(-x)=|x|$. Both terms on the left are convex.
Their distributional Hessians are positive semidefinite matrix
measures whose sum is the smooth Hessian of $|x|$ away from the
origin. Hence $H_K$ has locally bounded second derivatives there.
Restriction to $\Sph$ gives $h\in C^{1,1}$ and
$0\le R_h\le I$. Differentiating~\eqref{eq:width} gives
the antipodal identity.

Formula~\eqref{eq:volume} is the quadratic volume formula of
Anciaux and Guilfoyle~\cite[Theorem~2]{AG2011}, specialized to
width one. It applies to $C^{1,1}$ support functions. Alternatively,
one can first use the smooth formula and then average over small
rotations. The averages preserve constant width and converge in
$C^1$, so both sides of~\eqref{eq:volume} converge.

The radius matrices of the two bodies lie between $0$ and $I$;
their difference therefore has operator norm at most one.
This proves the Hessian bound. Along a unit speed great circle,
Taylor's inequality gives
$|g(s)-g(0)-s g'(0)|\le s^2$. Taking $s=g'(0)/2$ and using
$|g(s)-g(0)|\le2\eta$ yields $|g'(0)|^2\le8\eta$.
\end{proof}

Fix the generating regular tetrahedron with vertices
$v_1,\ldots,v_4$, centered at the origin, and write
\[
 u_{ij}=v_i-v_j\quad(i\ne j).
\]
These twelve vectors are unit vectors. Since $M$ contains the
tetrahedron and has diameter one, its support point in direction
$u_{ij}$ is $v_i$. In particular,
\begin{equation}\label{eq:sixvalues}
 h_M(u_{ij})=v_i\cdot u_{ij}=\frac12.
\end{equation}

\begin{lemma}\label{lem:normalization}
There exist $C,\varepsilon_0>0$ with the following property.
If $K$ has constant width one and $d_H(K,M)<\varepsilon_0$,
then a rigid motion sends $K$ to a body $\widetilde K$ such that
\begin{equation}\label{eq:normalization}
 h_{\widetilde K}(u_{ij})=\frac12\quad(i\ne j),
 \qquad
 d_H(\widetilde K,M)\le C d_H(K,M).
\end{equation}
The required rotation and translation tend to the identity as
$d_H(K,M)\to0$.

There is also a neighborhood of the identity in the group of
rigid motions on which
\begin{equation}\label{eq:rigid-inverse}
 \norm{Q-I}+|a|
 \le C\max_{i<j}\abs{h_{QM+a}(u_{ij})-\tfrac12}.
\end{equation}
\end{lemma}

\noindent\emph{Idea of the proof.}
The six independent support values provide coordinates for rigid
motions near $M$. An infinitesimal motion preserving these values
would have zero velocity at all four vertices, and is therefore
zero. The uniform Hessian bound turns Hausdorff closeness into
$C^1$ closeness of support functions, which permits the same
normalization for every nearby body.

\begin{proof}
For $i<j$, consider
\[
 \Phi_K(Q,t)_{ij}
   =h_K(Qu_{ij})-t\cdot Qu_{ij}-\frac12,
       \qquad (Q,t)\in SO(3)\times\R^3.
\]
This is the support-value map for $Q^T(K-t)$.
At $K=M$ and $(Q,t)=(I,0)$, its derivative in a direction
$(\Omega,a)$, with $\Omega$ skew-symmetric, is
\begin{equation}\label{eq:derivative}
 D\Phi_M(I,0)(\Omega,a)_{ij}
       =-(a+\Omega v_i)\cdot u_{ij}.
\end{equation}
Indeed, the derivative of the homogeneous support function at
$u_{ij}$ is $v_i$.

Suppose~\eqref{eq:derivative} vanishes for $i<j$.
The same equations then hold for the reversed pairs, since
$\Omega(v_i-v_j)\cdot(v_i-v_j)=0$.
For each $i$, the vector $a+\Omega v_i$ is orthogonal to the
three independent vectors $u_{ij}$, $j\ne i$. Thus
$a+\Omega v_i=0$ for every $i$. Subtracting these equations
gives $\Omega=0$, and then $a=0$. The derivative is invertible.

Put $\zeta=d_H(K,M)$. Lemma~\ref{lem:support} implies
$h_K\to h_M$ in $C^1$ as $\zeta\to0$.
In fixed local coordinates for the group of rigid motions,
the maps $\Phi_K$ are therefore $C^1$ close to $\Phi_M$.
Let $A=D\Phi_M(I,0)$ in these coordinates. On a sufficiently
small fixed coordinate ball, the map
$z\mapsto z-A^{-1}\Phi_K(z)$ has Lipschitz constant at most
$1/2$ when $\zeta$ is small. Its value at zero has norm at most
$C\zeta$. It maps a ball of radius $C'\zeta$ into itself,
for a fixed sufficiently large $C'$. The contraction theorem
gives a zero with coordinate norm $O(\zeta)$.
This proves~\eqref{eq:normalization} for $i<j$; the other values
follow from constant width. The estimate for the Hausdorff
distance follows from the same bound on the motion.

The map $(Q,a)\mapsto(h_{QM+a}(u_{ij}))_{i<j}$ has the
same invertibility property. Its local inverse is Lipschitz,
which gives~\eqref{eq:rigid-inverse}.
\end{proof}

For the rest of the local comparison, $K$ is in the normalized
placement~\eqref{eq:normalization}, and
\begin{equation}\label{eq:g-eta}
 g=h_M-h_K,\qquad \eta=\norm g_\infty.
\end{equation}
In particular, $g$ is odd and $g(u_{ij})=0$.

\section{The spherical regions}\label{sec:regions}

\subsection{Triangles and squares}
For each $i$, let $U_i$ be the spherical triangle generated by
$u_{ij}$, $j\ne i$. On $U_i$ the support point of $M$ is $v_i$;
thus
\begin{equation}\label{eq:triangle-support}
 h_M(u)=v_i\cdot u\quad(u\in U_i),\qquad
 h_M(u)=1+v_i\cdot u\quad(u\in -U_i).
\end{equation}
Subadditivity of $H_K$ and the normalized values at the three
generators imply
\begin{equation}\label{eq:triangle-sign}
 g\ge0\ \hbox{on }U_i,\qquad g\le0\ \hbox{on }-U_i.
\end{equation}
Indeed, $H_K(\sum_{j\ne i}\lambda_j u_{ij})
\le\sum_{j\ne i}\lambda_j h_K(u_{ij})$ for $\lambda_j\ge0$,
and the expression on the right is
$v_i\cdot\sum_{j\ne i}\lambda_j u_{ij}$.

The twelve $u_{ij}$ are the vertices of a cuboctahedron.
Radial projection of its faces partitions $\Sph$ into the eight
triangles $\pm U_i$ and six spherical squares. Opposite squares
correspond to opposite edges of the tetrahedron. From each pair
of squares, choose the one associated with the edge retained in
$M$, and denote the collection of three chosen squares by $\DD$.
Up to sets of area zero,
\[
 \HH=\bigcup_{i=1}^4 U_i\ \cup\ \bigcup_{D\in\DD}D
\]
contains exactly one of $u,-u$. We put
\begin{equation}\label{eq:N}
 N=\int_{\HH}|g|\dd\sigma
      =\frac12\norm g_{L^1(\Sph)}.
\end{equation}

\subsection{Coordinates on a chosen square}
We use separate Euclidean coordinates for each $D\in\DD$.
Write the four vertices as
\begin{equation}\label{eq:vertices-local}
 p_\pm=(0,0,\pm\tfrac12),\qquad
 q_\pm=(b,\pm\tfrac12,0),\qquad b=\frac1{\sqrt2},
\end{equation}
so that the retained arc joins $q_-$ to $q_+$.
Changing the origin adds the same linear function to $h_M$ and
$h_K$ and leaves $g$ and all radius matrices unchanged. Put
\begin{equation}\label{eq:constants}
 \alpha=\arctan b,\qquad \beta=\frac\pi6,\qquad
 r=\cos\beta=\frac{\sqrt3}{2}.
\end{equation}
The retained arc is
\begin{equation}\label{eq:retained-arc}
 c(s)=r(\cos s,\sin s,0),\qquad -\alpha\le s\le\alpha.
\end{equation}
In longitude and latitude coordinates
\[
 u(\theta,\phi)
  =(\cos\phi\cos\theta,\cos\phi\sin\theta,\sin\phi),
\]
the square is
\begin{equation}\label{eq:square}
 D=\{|\theta|\le\alpha,\ |\phi|\le A(\theta)\},
 \qquad A(\theta)=\arctan(b\cos\theta).
\end{equation}
This follows from
$|u_y/u_x|\le b$ and $|u_z/u_x|\le b$.
Notice that $\beta\le A(\theta)\le\alpha$.
Let
\[
 D_0=\{|\theta|\le\alpha,\ |\phi|\le\beta\},
 \qquad D_1=D\setminus D_0.
\]
These regions are shown in Figure~\ref{fig:square}.

\begin{lemma}\label{lem:lens}
On $D$, in the coordinates~\eqref{eq:vertices-local},
\begin{equation}\label{eq:lens}
 h_M(u(\theta,\phi))=
 \begin{cases}
  r\cos\phi,&|\phi|\le\beta,\\
  1-\tfrac12|\sin\phi|,&\beta\le|\phi|\le A(\theta).
 \end{cases}
\end{equation}
The principal radii on $D_0$ are $0$ in the meridional direction
and $r/\cos\phi$ in the transverse direction. On $D_1$, both
principal radii are one.
For a fixed $\theta$, the continuation
$A(\theta)\le\phi\le\pi/2$ lies in $-U_{p_-}$, and the
continuation $-\pi/2\le\phi\le-A(\theta)$ lies in $-U_{p_+}$.
\end{lemma}

\begin{proof}
The body $M$ is contained in the lens
$B(p_+,1)\cap B(p_-,1)$ and contains the arc~\eqref{eq:retained-arc}.
For $|\phi|\le\beta$, the lens is supported at $c(\theta)$,
which gives the first formula.

Consider the upper band and put $s(u)=1+p_-\cdot u$.
At $\phi=\beta$, $s=h_M$ and their meridional derivatives
agree. At $\phi=A(\theta)$ the normal belongs to the triangle
generated by $q_\pm-p_-$ and $p_+-p_-$, namely $-U_{p_-}$.
Hence $s=h_M$ there by~\eqref{eq:triangle-support}.
The function $f=s-h_M$ satisfies
$f_{\phi\phi}+f\ge0$, because the meridional radius of $h_M$
is at most one. Since $f(\beta)=f_\phi(\beta)=0$,
\[
 f(A)=\int_\beta^A\sin(A-t)
                  (f_{\phi\phi}+f)(t)\dd t.
\]
The left side is zero and the integrand is nonnegative.
Thus $f=0$ throughout the band. The lower band is treated
in the same way. The descriptions of the continued meridians
follow from the three generating rays of the corresponding
triangles. Finally, differentiating~\eqref{eq:lens} gives
the radius matrices.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=4.4cm,y=3.0cm,font=\small]
 \fill[edgecolor!9] (-.6154797,-.5235988) rectangle (.6154797,.5235988);
 \fill[black!15] (-.6154797,.5235988)
  -- plot[domain=-.6154797:.6154797,samples=70]
       (\x,{atan(cos(\x r)/sqrt(2))*pi/180}) -- cycle;
 \fill[black!15] (-.6154797,-.5235988)
  -- plot[domain=-.6154797:.6154797,samples=70]
       (\x,{-atan(cos(\x r)/sqrt(2))*pi/180}) -- cycle;
 \draw[thick] plot[domain=-.6154797:.6154797,samples=70]
       (\x,{atan(cos(\x r)/sqrt(2))*pi/180});
 \draw[thick] plot[domain=-.6154797:.6154797,samples=70]
       (\x,{-atan(cos(\x r)/sqrt(2))*pi/180});
 \draw[thick] (-.6154797,-.5235988)--(-.6154797,.5235988);
 \draw[thick] (.6154797,-.5235988)--(.6154797,.5235988);
 \draw[dashed] (-.6154797,.5235988)--(.6154797,.5235988);
 \draw[dashed] (-.6154797,-.5235988)--(.6154797,-.5235988);
 \node at (-.22,0) {$D_0$};
 \draw[gray] (-.70,.75)--(-.24,.566);
 \node[left] at (-.70,.75) {$D_1$};
 \draw[gray] (-.70,-.75)--(-.24,-.566);
 \node[left] at (-.70,-.75) {$D_1$};
 \draw[edgecolor,->] (.32,-.91)--(.32,.91);
 \node at (-.19,.86) {$-U_{p_-}$};
 \node at (-.19,-.86) {$-U_{p_+}$};
 \node[left] at (-.6154797,0) {$\theta=-\alpha$};
 \node[right] at (.6154797,0) {$\theta=\alpha$};
 \node[right] at (.65,.5235988) {$\phi=\beta$};
 \node[right] at (.65,-.5235988) {$\phi=-\beta$};
 \node[above] at (.32,.91) {a meridian};
\end{tikzpicture}
\caption{A chosen spherical square in $(\theta,\phi)$ coordinates.
The middle band has one zero principal radius. The two outer bands
have both principal radii equal to one. Each meridian continues
into the adjacent spherical face triangles.}
\label{fig:square}
\end{figure}

\subsection{The volume difference}
Put
\[
 w=1-\tr R_{h_M}.
\]
This function is odd almost everywhere. By
Lemma~\ref{lem:lens}, on a chosen square it has the values
\begin{equation}\label{eq:w}
 w=
 \begin{cases}
   1-r/\cos\phi,&D_0,\\
   -1,&D_1.
 \end{cases}
\end{equation}
On $U_i$ it equals one. Expanding~\eqref{eq:volume} and
integrating by parts on the whole sphere gives
\begin{equation}\label{eq:energy}
 \vol(K)-V_M
 =L(g)+\int_{\HH}\left(g^2-\frac12|\nabla g|^2\right)\dd\sigma,
\end{equation}
where
\begin{equation}\label{eq:L}
 L(g)=\sum_{i=1}^4\int_{U_i}g\dd\sigma
       +\sum_{D\in\DD}\int_D w g\dd\sigma.
\end{equation}
Indeed, the linear term on the whole sphere is
$\tfrac12\int_{\Sph}(1-\tr R_{h_M})g\dd\sigma$.
The integrand is even, as are the quadratic terms.
The integration by parts is valid for $C^{1,1}$ functions.

All integrals in the coordinates of~\eqref{eq:square} use
$\dd\sigma=\cos\phi\dd\phi\dd\theta$. The spherical metric is
$\dd\phi^2+\cos^2\phi\dd\theta^2$.

\section{A lower bound for the linear term}\label{sec:linear}

On each middle band $D_0$, let $B(\theta,\phi)$ solve
\[
 B_{\phi\phi}+B=0,\qquad
 B(\theta,\pm\beta)=g(\theta,\pm\beta),
\]
and put $P=g-B$ there. The meridional radius of $h_K$ lies
between zero and one. Lemma~\ref{lem:lens} therefore gives,
on every continued meridian,
\begin{equation}\label{eq:meridional-signs}
 g_{\phi\phi}+g\le0\quad(|\phi|<\beta),\qquad
 g_{\phi\phi}+g\ge0\quad(\beta<|\phi|<\pi/2).
\end{equation}
These inequalities can be interpreted in distributions on each
meridian. They also follow by restricting the homogeneous
convexity inequalities to its plane.

The function $P/\cos\phi$ is concave as a function of
$\tan\phi$, and it vanishes at the two endpoints. In particular,
$P\ge0$. Define
\begin{equation}\label{eq:J}
 J(g)=\sum_{D\in\DD}\int_{D_0}
                 \left(1-\frac r{\cos\phi}\right)P\dd\sigma.
\end{equation}
The weight is nonnegative, so $J(g)\ge0$.

\begin{lemma}\label{lem:linear}
There is $c_0>0$ such that every normalized competitor satisfies
\begin{equation}\label{eq:linear}
 L(g)\ge J(g),\qquad L(g)\ge c_0N.
\end{equation}
No smallness assumption on $\eta$ is needed in this lemma.
\end{lemma}

\noindent\emph{Idea of the proof.}
We integrate the meridional inequalities against a function $q$
which is negative on the middle band and positive just outside it.
On the square, $q''+q$ is exactly the density of the linear term.
The positive parts of $q$ are continued into the adjacent face
triangles, using only one quarter of their available contribution.
Each triangle is used at most three times. A small perturbation
of the forcing then gives a uniform lower bound by $\int|g|$.

\begin{proof}
Fix $\theta$ and write $A=A(\theta)\in[\beta,\alpha]$.
Primes in this proof denote differentiation in $\phi$.
On $[-\beta,\beta]$, let $q$ be the even solution of
\[
 q''+q=\cos\phi-r,\qquad q(-\beta)=q(\beta)=0.
\]
The Dirichlet Green function of $\dd^2/\dd\phi^2+1$ is
negative on an interval of length less than $\pi$. Since the
forcing is positive in the interior, $q<0$ there. Explicitly,
\begin{equation}\label{eq:q}
 q(\phi)=\frac12\phi\sin\phi-r+
          \left(1-\frac12\beta\tan\beta\right)\cos\phi,
 \qquad
 k:=q'(\beta)=\frac{\beta}{\sqrt3}-\frac14>0.
\end{equation}

Continue $q$ and $q'$ to the right using
$q''+q=-\cos\phi$ on $[\beta,A]$ and
$q''+q=-\cos\phi/4$ on $[A,\pi/2]$.
For $0<s\le A-\beta$, the sine-kernel formula gives
\begin{equation}\label{eq:q-positive}
 \begin{split}
 q(\beta+s)
 &=k\sin s-\int_0^s\sin(s-v)\cos(\beta+v)\dd v\\
 &\ge k\sin s-r(1-\cos s)>0.
 \end{split}
\end{equation}
For the last inequality, use
\[
 k>\frac1{20},\qquad
 r\tan\frac{\alpha-\beta}{2}
 <\frac{3-\sqrt6}{4(\sqrt6+1)}<\frac1{25}.
\]
The final inequality is equivalent to $71<29\sqrt6$.
At the other endpoint, the forcing is everywhere at most
$-\cos\phi/4$, and hence
\begin{equation}\label{eq:q-negative-end}
 \begin{split}
 q(\pi/2)
 &\le kr-\frac14\int_\beta^{\pi/2}\cos^2 v\dd v\\
 &=\frac\pi{24}-\frac{3\sqrt3}{32}<0.
 \end{split}
\end{equation}
There is therefore a first zero
$\gamma\in(A,\pi/2)$ after $\beta$.
Reflect the construction to the left and stop at $-\gamma$.
On the two exterior intervals $q\ge0$, while
$g''+g\ge0$ by~\eqref{eq:meridional-signs}.
At the stopping points $g\le0$ by
Lemma~\ref{lem:lens} and~\eqref{eq:triangle-sign}.
Also $q'(\gamma)\le0$ and $q'(-\gamma)\ge0$.
Integration by parts gives
\begin{align}
 \int_{-\gamma}^{\gamma}(q''+q)g\dd\phi
 &=\int_{-\gamma}^{\gamma}q(g''+g)\dd\phi
                  +[q'g-qg']_{-\gamma}^{\gamma}\notag\\
 &\ge\int_{-\beta}^{\beta}q(g''+g)\dd\phi
   =\int_{-\beta}^{\beta}(\cos\phi-r)P\dd\phi.
 \label{eq:q-ibp}
\end{align}
For the last equality, replace $g$ by $P$ and integrate by
parts again, using the zero endpoint values of $P$ and $q$.

The part of the left side over $[-A,A]$ is
$\int_{-A}^A wg\cos\phi\dd\phi$. The remaining parts are
one quarter of the integral of $-g$ over subsets of the two
adjacent face triangles. Integrate in $\theta$ and sum over
the three chosen squares. Each such parametrization is
one-to-one on its triangle portion, apart from a pole of
area zero. A fixed triangle can be used at most three times,
since there are three chosen squares. After antipodal
identification, the total amount used is at most
$\tfrac34\sum_i\int_{U_i}g\dd\sigma$. Consequently,
\begin{equation}\label{eq:linear-strong}
 L(g)\ge J(g)+\frac14\sum_{i=1}^4\int_{U_i}g\dd\sigma.
\end{equation}
This proves the first inequality.

For the second inequality, choose a small number $\epsilon>0$
and replace the forcing on the whole square by
\begin{equation}\label{eq:perturbed-forcing}
 q_\epsilon''+q_\epsilon
     =q''+q-\epsilon\,\sgn(g)\cos\phi.
\end{equation}
The forcing in the continued triangle portions remains
$-\cos\phi/4$. First solve the perturbed Dirichlet problem
on $[-\beta,\beta]$, and then continue separately from each
endpoint. The Green kernel and its first derivative are
bounded on this fixed interval. The initial-value sine
kernel is bounded on the subsequent intervals. It follows that
the change in $q$ is at most $C\epsilon$ in $C^1$, uniformly
in $A$ and in the measurable function $\sgn(g)$.

We record why the required signs persist uniformly.
On the middle interval, $q$ is strictly negative away from
the endpoints, and its endpoint derivatives are $-k,k$.
The zero endpoint values and the $C^1$ bound preserve this
sign for sufficiently small $\epsilon$.
On the first exterior interval,~\eqref{eq:q-positive} is at least
\[
 \left(k-r\tan\frac{\alpha-\beta}{2}\right)\sin s.
\]
The change there is $O(\epsilon s)$, because the value at
$s=0$ is still zero. Thus positivity persists up to $A$.
Finally, the strictly negative uniform bound in
\eqref{eq:q-negative-end} persists at $\pi/2$.
On each side we can stop at the first exterior zero, which
lies beyond the square.

Apply~\eqref{eq:q-ibp} with $q_\epsilon$ and these stopping
points. Its middle integral is nonnegative by
\eqref{eq:meridional-signs} and $q_\epsilon<0$.
The change of the forcing on the square contributes
$-\epsilon\int_D|g|\dd\sigma$. The same triangle counting
therefore gives
\[
 L(g)\ge
 \epsilon\sum_{D\in\DD}\int_D|g|\dd\sigma+
            \frac14\sum_{i=1}^4\int_{U_i}g\dd\sigma.
\]
Fixing such an $\epsilon$ proves the second inequality
in~\eqref{eq:linear}, with $c_0=\min(\epsilon,1/4)$.
\end{proof}

\section{Control of the gradient term}\label{sec:gradient}

The negative term in~\eqref{eq:energy} has to be estimated
uniformly over all nearby bodies. The following lemma supplies
the needed coefficient.

\begin{lemma}\label{lem:gradient}
If $K$ is normalized and $\eta=\norm g_\infty\le1$, then
\begin{equation}\label{eq:gradient}
 \int_{\HH}|\nabla g|^2\dd\sigma
       \le J(g)+C\sqrt\eta\,N.
\end{equation}
\end{lemma}

\noindent\emph{Idea of the proof.}
On a vertex triangle, a suitable planar version of $g$ is
nonnegative and concave. Its maximum and total variation are
therefore controlled by its integral. Concavity along meridians
gives a similar estimate for $g_\phi$ on the squares.
The transverse derivative requires a more precise argument.
On the outer bands, $g_{\theta\theta}$ is bounded below by
$-C\sqrt\eta$. On the middle band the additional negative
term is exactly $-w\cos^2\phi$. Subtracting the sine
interpolant $B$ and integrating by parts makes this term
appear as $J(g)$, with coefficient one.

\subsection{The triangular regions}
Put
\begin{equation}\label{eq:Hm}
 H=\sqrt{8\eta},\qquad
 m=\max_{\bigcup_i U_i}g.
\end{equation}
By Lemma~\ref{lem:support}, $\norm{\nabla g}_\infty\le H$.
In particular, all first coordinate derivatives on the fixed
squares are bounded by $CH$.

Fix one of the triangles and let $n$ be its central unit normal.
In gnomonic coordinates write
\[
 u=\frac{n+x}{\sqrt{1+|x|^2}},\quad x\perp n,\qquad
 f(x)=\sqrt{1+|x|^2}\,
           g\left(\frac{n+x}{\sqrt{1+|x|^2}}\right).
\]
The spherical triangle is represented by a fixed bounded
planar triangle $T$. By~\eqref{eq:triangle-support},
$f(x)=v_i\cdot(n+x)-H_K(n+x)$ is concave and nonnegative.
If $x_*$ maximizes $f$, then
$f\ge\tfrac12\max_T f$ on $(T+x_*)/2$.
The coordinate factors and the area Jacobian are bounded
above and below on $T$. It follows that
\begin{equation}\label{eq:mN}
 m\le C\sum_i\int_{U_i}g\dd\sigma\le CN.
\end{equation}

On every line parallel to either coordinate axis, the total
variation of a nonnegative concave function is at most twice
its maximum. Integrating along these lines gives
$\int_T|\nabla f|\le C\max_T f$. Returning to the sphere
and summing over the four triangles yields
\begin{equation}\label{eq:triangle-grad}
 \sum_i\int_{U_i}|\nabla g|\dd\sigma\le Cm,\qquad
 \sum_i\int_{U_i}|\nabla g|^2\dd\sigma\le CHm.
\end{equation}

\subsection{The meridional derivative}
Fix a meridian of a chosen square and put
\begin{equation}\label{eq:F}
 t=\tan\phi,\qquad
 F(t)=\frac{g(\theta,\phi)}{\cos\phi},\qquad
 \tau=\tan\beta.
\end{equation}
A direct differentiation gives
\begin{equation}\label{eq:Fsecond}
 g_{\phi\phi}+g=\frac{F''(t)}{\cos^3\phi}.
\end{equation}
Thus $F$ is concave on $[-\tau,\tau]$ and convex on each
of the exterior half-lines. The values of $g$ at the poles
are zero, because these poles are directed edge normals
$p_+-p_-$ and $p_--p_+$. The Lipschitz property of $g$
therefore makes $F$ bounded as $t\to\pm\infty$.
A bounded convex function on a right half-line is
nonincreasing; on a left half-line it is nondecreasing.
Consequently, the maximum of $F$ on the square slice is
attained in $[-\tau,\tau]$.

At $\phi=\pm A(\theta)$, the triangle data give
$|g|\le m$. Monotonicity on the exterior intervals, followed
by concavity on the middle interval, gives the uniform bound
\begin{equation}\label{eq:lowerg}
 g\ge-Cm\quad\hbox{on every }D\in\DD.
\end{equation}
Choose a fixed $C_1$ large enough that $F+C_1m\ge0$ on
the square slice. On $[-\tau,\tau]$, this is a nonnegative
concave function. A comparison with the two line segments
joining a point of maximum to the endpoints gives
\[
 \max_{[-\tau,\tau]}(F+C_1m)
        \le C\int_{-\tau}^{\tau}(F+C_1m)\dd t.
\]
On each of the three pieces of the square slice, $F$ is
monotone or concave, and its total variation is at most
twice its oscillation. Since $\cos\phi$ is bounded away
from zero on $D$, this proves
\begin{equation}\label{eq:meridian-TV}
 \int_{-A(\theta)}^{A(\theta)}|g_\phi|\dd\phi
       \le C\left(m+\int_{-\beta}^{\beta}|g|\dd\phi\right).
\end{equation}
Multiplying by the uniform derivative bound $H$ and
integrating in $\theta$, we obtain, using~\eqref{eq:mN},
\begin{equation}\label{eq:meridian-grad}
 \sum_{D\in\DD}\int_D g_\phi^2\dd\sigma\le CHN.
\end{equation}

\subsection{The transverse derivative}
For the transverse unit vector $e_\theta$, the radius matrix
has the component
\[
 R_g(e_\theta,e_\theta)
     =\frac{g_{\theta\theta}}{\cos^2\phi}
                  -\tan\phi\,g_\phi+g.
 \]
Since $R_{h_K}\le I$, Lemma~\ref{lem:lens} implies
\begin{equation}\label{eq:transverse-lower}
 \frac{g_{\theta\theta}}{\cos^2\phi}\ge
 \begin{cases}
   -w-CH,&D_0,\\
   -CH,&D_1.
 \end{cases}
\end{equation}
Here we used $|g|\le\eta\le H$ and
$|g_\phi|\le H$.

Let $b_\pm(\theta)=g(\theta,\pm\beta)$. The outer-band
inequality implies
\begin{equation}\label{eq:trace}
 b_\pm''\ge-CH
 \quad\hbox{in distributions on }(-\alpha,\alpha).
\end{equation}
To justify the trace, fix a compact subinterval of
$(-\alpha,\alpha)$ and approach $\pm\beta$ by latitudes
in $D_1$ for which~\eqref{eq:transverse-lower} holds
almost everywhere. Uniform convergence of the restrictions
of $g$ permits passage to the limit against nonnegative
smooth test functions. Compact subintervals exhaust the
required interval.

The interpolant introduced in Section~\ref{sec:linear} is
\begin{equation}\label{eq:B}
 B(\theta,\phi)=
  \frac{\sin(\beta-\phi)}{\sin(2\beta)}\,b_-(\theta)
 +\frac{\sin(\beta+\phi)}{\sin(2\beta)}\,b_+(\theta).
\end{equation}
The coefficients are bounded and nonnegative on $D_0$.
By~\eqref{eq:trace},~\eqref{eq:lowerg} and the derivative bound,
\begin{equation}\label{eq:B-bounds}
 B_{\theta\theta}\ge-CH,\qquad
 |B_\theta|\le CH,\qquad B\ge-Cm,\qquad
 0\le P=g-B\le |g|+Cm.
\end{equation}

Fix $|\phi|<\beta$ and put $I=[-\alpha,\alpha]$.
Twice integrating by parts in $\theta$ gives the identity
\begin{equation}\label{eq:transverse-ibp}
 \int_I g_\theta^2\dd\theta
  =[g g_\theta-Bg_\theta+B_\theta g]_{\partial I}
     -\int_I P g_{\theta\theta}\dd\theta
     -\int_I g B_{\theta\theta}\dd\theta.
\end{equation}
The endpoint values of $g$ are bounded by $m$, since the
vertical sides of the square lie on triangle boundaries.
The endpoint values of $B$ are bounded by $Cm$, since
its four corner values are triangle data as well.
Thus the boundary term in~\eqref{eq:transverse-ibp}
has absolute value at most $CHm$.

In the last integral, replace $g$ by $g+C_2m\ge0$,
where $C_2$ is a fixed constant from~\eqref{eq:lowerg}.
The resulting correction is
$C_2m[B_\theta]_{\partial I}$, of absolute value at most
$CHm$. The lower bound for $B_{\theta\theta}$ now gives
\[
 -\int_I g B_{\theta\theta}\dd\theta
        \le CH\left(m+\int_I|g|\dd\theta\right).
\]
Use $P\ge0$,~\eqref{eq:transverse-lower}
and~\eqref{eq:B-bounds} for the remaining integral.
We obtain
\begin{equation}\label{eq:transverse-middle}
 \int_I g_\theta^2\dd\theta
    \le\cos^2\phi\int_I wP\dd\theta
           +CH\left(m+\int_I|g|\dd\theta\right).
\end{equation}

For an outer latitude, $\beta<|\phi|<\alpha$, put
$I_\phi=\{\theta:A(\theta)\ge|\phi|\}$. This is an interval
whose endpoints lie on triangle boundaries. One integration
by parts, using $g+C_2m\ge0$, gives
\begin{align}
 \int_{I_\phi}g_\theta^2\dd\theta
 &= [(g+C_2m)g_\theta]_{\partial I_\phi}
       -\int_{I_\phi}(g+C_2m)g_{\theta\theta}\dd\theta\notag\\
 &\le CH\left(m+\int_{I_\phi}|g|\dd\theta\right).
 \label{eq:transverse-outer}
\end{align}
All functions on these slices are $C^{1,1}$; the
identities and inequalities hold on almost every slice,
which suffices for Fubini's theorem.

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:gradient}]
Since
$|\nabla g|^2=g_\phi^2+g_\theta^2/\cos^2\phi$,
divide~\eqref{eq:transverse-middle} and
\eqref{eq:transverse-outer} by $\cos^2\phi$ and integrate
against $\cos\phi\dd\phi$. The coefficient of
$\int_{D_0}wP\dd\sigma$ is one. All other terms are
bounded by $CHN$ using~\eqref{eq:mN} and the fixed
coordinate bounds. Adding~\eqref{eq:triangle-grad}
and~\eqref{eq:meridian-grad} proves~\eqref{eq:gradient}.
\end{proof}

\section{Proof of the local estimate}\label{sec:conclusion}

Combining~\eqref{eq:energy} with Lemmas~\ref{lem:linear}
and~\ref{lem:gradient} gives
\begin{equation}\label{eq:gap-N}
 \begin{split}
 \vol(K)-V_M
 &\ge L(g)-\frac12J(g)-C\sqrt\eta\,N\\
 &\ge \left(\frac{c_0}{2}-C\sqrt\eta\right)N.
 \end{split}
\end{equation}
Thus the volume difference is bounded below by a positive
multiple of $N$ when $\eta$ is sufficiently small.
It remains to compare $N$ with the uniform norm.

\begin{lemma}\label{lem:distance-exponent}
For every normalized competitor with $\eta\le1$,
\begin{equation}\label{eq:N-eta}
 N\ge c\eta^{3/2}.
\end{equation}
\end{lemma}

\noindent\emph{Idea of the proof.}
If a fixed proportion of the maximum occurs on a triangle,
concavity there already gives $N\ge c\eta$. Otherwise,
the positive maximum occurs on a square. Meridian concavity
spreads it across a fixed meridional interval, while the
gradient bound spreads it across a transverse interval of
length comparable to $\sqrt\eta$. Their product gives
the exponent $3/2$.

\begin{proof}
Use the notation $m$ from~\eqref{eq:Hm} and choose a small
fixed number $a>0$. If $m\ge a\eta$, then~\eqref{eq:mN}
gives $N\ge ca\eta\ge ca\eta^{3/2}$.

Suppose $m<a\eta$. By~\eqref{eq:lowerg}, the negative
values of $g$ on the chosen squares have absolute value
at most $C a\eta$, and its values on all triangles
have absolute value at most $a\eta$.
Choose $a$ so small that both are less than $\eta$.
Oddness then implies that $g$ attains the value $\eta$
on one of the chosen squares.

On that meridian, the function $F$ of~\eqref{eq:F}
has its maximum in the middle band. Since
$\cos\phi\ge r$ there, some
$(\theta_0,\phi_0)\in D_0$ satisfies
$g(\theta_0,\phi_0)\ge r\eta$.
The gradient estimate in~\eqref{eq:hessian-gradient}
gives an interval $I\subset[-\alpha,\alpha]$ of length
at least $c\sqrt\eta$, adjacent to $\theta_0$ if necessary,
on which
\[
 g(\theta,\phi_0)\ge\frac r2\eta.
\]
For each $\theta\in I$, $F+C_1m$ is nonnegative and
concave on $[-\tau,\tau]$. The same line-segment
comparison used in Section~\ref{sec:gradient} gives
\[
 \int_{-\beta}^{\beta}|g(\theta,\phi)|\cos\phi\dd\phi
                 \ge c_1\eta-C_3m.
\]
Decrease the fixed $a$ once more so that
$C_3a\le c_1/2$. Integrating over $I$ proves
\eqref{eq:N-eta}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The infimum in~\eqref{eq:delta} is attained: rotations
form a compact set, and translations in a minimizing
sequence are bounded. Apply an initial rigid motion so
that $d_H(K,M)=\delta(K,M)$, and then use
Lemma~\ref{lem:normalization}. For the resulting support
difference,
\[
 \delta(K,M)\le\eta\le C\delta(K,M).
\]
Choose $\varepsilon$ so small that the coefficient in
\eqref{eq:gap-N} is at least $c_0/4$.
Lemma~\ref{lem:distance-exponent} now yields
\[
 \vol(K)-V_M\ge cN\ge c'\eta^{3/2}
                    \ge c'\delta(K,M)^{3/2}.
\]
Volumes and the distance $\delta$ are unchanged by the
rigid motions. This proves the theorem.
\end{proof}

\section{A short arc switch and sharpness}\label{sec:sharp}

\noindent\emph{Idea of the construction.}
Insert two nearby points into the interior of one retained
circular edge. The edge is now split into three pieces.
Keep the two outer pieces, and replace the middle piece by
the other edge in its dual pair. The general Meissner
construction guarantees constant width. The volume change
can be computed from this single pair. Its first nonzero
term is cubic in the separation of the inserted points,
whereas the support change is quadratic.

\subsection{The construction}
Keep the coordinates~\eqref{eq:vertices-local} and the
arc~\eqref{eq:retained-arc} for any one of the edges retained
in $M$. For $0<t<\alpha$, put
\[
 c_-=c(-t),\qquad c_+=c(t),\qquad
 X_t=\{p_-,p_+,q_-,q_+,c_-,c_+\}.
\]
A diameter-one set of $n\ge4$ points is called extremal if
it has $2n-2$ diametric pairs.
The six points of $X_t$ have diameter one and ten diametric pairs.
There are the six pairs of tetrahedral vertices and the
four pairs joining $c_\pm$ to $p_\pm$.
All other distances are chords of the circle
\eqref{eq:retained-arc} with angular separation less than
$2\alpha$, and hence are less than one.
Thus $X_t$ is an extremal six-point set.

We use the following standard construction of Meissner
polyhedra~\cite{MontejanoRoldan2017,HyndDensity2024}.
For a finite extremal set $X$ of diameter one, the edges
of the ball polyhedron $\bigcap_{x\in X}B(x,1)$ occur in
dual pairs. The four cross distances between the endpoints
of two dual edges equal one. Select one edge from each pair.
Intersecting the unit balls centered at $X$ and at all points
of the selected edges gives a body of constant width one.
The selected edges are retained in the resulting body.
Degree-two vertices are included in this construction.

For $X_t$, the original edge is subdivided at $c_-,c_+$.
The inner subarc $c([-t,t])$ is dual to a circular arc
with endpoints $p_-,p_+$. To describe this arc, put
\begin{equation}\label{eq:rho}
 \rho_t=\sqrt{1-r^2\sin^2t}.
\end{equation}
It is the short arc on the negative $x$ side of the circle
\begin{equation}\label{eq:dual-circle}
 (x-r\cos t)^2+z^2=\rho_t^2,\qquad y=0.
\end{equation}
Indeed, it is the intersection of the two unit spheres
centered at $c_-,c_+$, and it joins $p_-$ to $p_+$.
The parametrization
\[
 d_t(v)=(r\cos t-\rho_t\cos v,\,0,\,\rho_t\sin v),
 \qquad |v|\le\arcsin\frac1{2\rho_t},
\]
shows that the arc lies in all the other required balls.
Every subchord between one endpoint and an arc point has
length at most the full chord, which is one.
For $q_\pm$, the squared distance is
\[
 |d_t(v)-q_\pm|^2
 =\rho_t^2+(r\cos t-b)^2+\frac14
                  -2\rho_t(r\cos t-b)\cos v.
\]
Since $r\cos t>b$ for $t<\alpha$, this expression has its
maximum one at the two endpoints.

The two other edges retained in $M$ remain available in
the refined ball polyhedron. They lie in $M$, so they
satisfy the new ball constraints. Their interiors lie
strictly inside the balls centered at $c_-$ and $c_+$.
To verify strictness, let $z$ be an interior point of
one of these edges. Its endpoints are a $p$ vertex and
a $q$ vertex, and $z_x>0$. For completeness, if $v$ is
the circular angle measured from its midpoint, then its
$x$ coordinate, up to reversing $v$, is
\[
 \frac b2\left(1+\frac{\sin v}{\sin\alpha}\right),
                  \qquad -\alpha<v<\alpha.
\]
Since $z,c(s)\in M$, we have $|z-c(s)|\le1$ on
$[-\alpha,\alpha]$. Equality at an interior parameter
$s=\pm t$ would make
$z_x\cos s+z_y\sin s$ have a local minimum there.
At any stationary point with $|s|<\pi/2$ and $z_x>0$,
its second derivative is $-z_x/\cos s<0$.
This is impossible.

Retaining all three subarcs of the original edge and the
other two original retained edges gives $M$ itself.
Define $K_t$ by changing only the inner choice: retain
the arc~\eqref{eq:dual-circle} in place of $c([-t,t])$,
and keep the other four choices. It is a Meissner
polyhedron of constant width one, containing $X_t$.
Figure~\ref{fig:switch} shows the change.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,line cap=round]
 \begin{scope}[x=4.4cm,y=5.7cm]
  \draw[gray] plot[domain=-35.26439:35.26439,samples=70]
    ({.8660254*sin(\x)},{.8660254*cos(\x)-.70});
  \draw[edgecolor,very thick] plot[domain=-35.26439:-20,samples=25]
    ({.8660254*sin(\x)},{.8660254*cos(\x)-.70});
  \draw[edgecolor,very thick] plot[domain=20:35.26439,samples=25]
    ({.8660254*sin(\x)},{.8660254*cos(\x)-.70});
  \draw[thick,dashed] plot[domain=-20:20,samples=40]
    ({.8660254*sin(\x)},{.8660254*cos(\x)-.70});
  \foreach \t/\s in {-35.26439/q_-,-20/c_-,20/c_+,35.26439/q_+}
    \fill ({.8660254*sin(\t)},{.8660254*cos(\t)-.70})
      circle[radius=.8pt] node[below=3pt] {$\s$};
  \node at (0,-.12) {original arc in the $xy$-plane};
 \end{scope}
 \begin{scope}[xshift=6.1cm,x=4.4cm,y=5.7cm]
  \draw[edgecolor,very thick] plot[domain=-.5:.5,samples=70]
    (\x,{.17+.8660254*cos(20)
        -sqrt(1-(.8660254*sin(20))^2-(\x)*(\x))});
  \foreach \z/\s in {-.5/p_-,.5/p_+}
    \fill (\z,.17) circle[radius=.8pt] node[above] {$\s$};
  \node at (0,-.12) {new retained arc in the $xz$-plane};
 \end{scope}
\end{tikzpicture}
\caption{The short arc switch. The two solid outer pieces
on the left are retained. The dashed middle piece is replaced
by the arc on the right. Every point of the latter is at
unit distance from both $c_-$ and $c_+$. The drawings show
the circular arcs in their respective planes, with separate
vertical offsets.}
\label{fig:switch}
\end{figure}

\subsection{The volume change}
Let
\begin{equation}\label{eq:ellxy}
 \ell=|c_+-c_-|=2r\sin t,\qquad
 x=2\arcsin(\ell/2),\qquad y=\frac\pi3.
\end{equation}
For angular chord lengths $a,b$, put
\begin{equation}\label{eq:edge-contribution}
 \mathcal F(a,b)=
       2b\cos(b/2)\arcsin\left(\frac{\sin(a/2)}{\cos(b/2)}\right).
\end{equation}
Here the first argument corresponds to the retained edge.
To specify the normalization, that edge has circular radius
$\cos(b/2)$, central angle
$2\arcsin(\sin(a/2)/\cos(b/2))$, and hence
$\mathcal F(a,b)$ is its arc length multiplied by $b$.
Combining the wedge and spindle contributions in
Bogosel's formula~\cite[Section~3]{Bogosel2026} gives
\begin{equation}\label{eq:polyhedron-volume}
 \vol=\frac{2\pi}{3}-\frac12\sum\mathcal F(a,b).
\end{equation}
In particular, three pairs with $a=b=\pi/3$ give
\eqref{eq:VM}.

The two bodies $M$ and $K_t$ differ only in the order of
the arguments for the inner pair. Therefore
\begin{equation}\label{eq:exact-switch}
 \vol(K_t)-V_M
        =\frac12\bigl(\mathcal F(x,y)-\mathcal F(y,x)\bigr).
\end{equation}
For fixed $y=\pi/3$, Taylor expansion at $x=0$ gives
\[
 \begin{split}
 \mathcal F(x,y)
       &=xy+\frac{y\tan^2(y/2)}{24}x^3+O(x^5),\\
 \mathcal F(y,x)
       &=xy+\frac{2\tan(y/2)-y}{8}x^3+O(x^5).
 \end{split}
\]
The linear terms cancel. Since $x=\ell+O(\ell^3)$ and
$\ell=\sqrt3\,t+O(t^3)$, we obtain
\begin{equation}\label{eq:cubic}
 \vol(K_t)-V_M=k\ell^3+O(\ell^5)
                    =3\sqrt3\,k t^3+O(t^5),
 \qquad
 k=\frac{10\pi/9-2\sqrt3}{48}>0.
\end{equation}
The positivity follows, for example, from
$\pi>9\sqrt3/5$.

\subsection{The Hausdorff distance}
The midpoint $(r\cos t-\rho_t,0,0)$ of the new retained
arc belongs to $K_t$. Conversely, averaging the two
squared-distance inequalities for the balls centered
at $c_-,c_+$ gives
\[
 (x-r\cos t)^2+y^2+z^2\le\rho_t^2
                  \quad\hbox{for }(x,y,z)\in K_t.
\]
Thus $\min_{K_t}x=r\cos t-\rho_t$. Constant width implies
$h_{K_t}(e_x)=1+\min_{K_t}x$, while $h_M(e_x)=r$.
Consequently,
\begin{equation}\label{eq:support-loss}
 \begin{split}
 h_M(e_x)-h_{K_t}(e_x)
 &=r(1-\cos t)-(1-\rho_t)\\
 &=\frac{r(1-r)}2\,t^2+O(t^4).
 \end{split}
\end{equation}
This gives $d_H(K_t,M)\ge ct^2$ for small $t$.

For the upper bound, let $S$ consist of the four vertices
and the three retained arcs generating $M$, so that
$M=\bigcap_{s\in S}B(s,1)$. Every point of $S$ is within
\[
 \omega_t=r(1-\cos t)
\]
of $K_t$: the generators outside the lost inner arc belong
to $K_t$, and the inner arc is within $\omega_t$ of
the chord $[c_-,c_+]\subset K_t$. Since $K_t$ has
diameter one,
\[
 K_t\subset\bigcap_{s\in S}B(s,1+\omega_t).
\]
Translate a fixed inball $B(0,r_0)\subset M$ to the origin.
For each $s\in S$, $|s|\le1-r_0$. Hence, for $z\in K_t$,
\[
 \left|\frac{z}{1+\omega_t/r_0}-s\right|
 \le
 \frac{|z-s|+(\omega_t/r_0)|s|}
      {1+\omega_t/r_0}\le1.
\]
It follows that
$K_t\subset(1+\omega_t/r_0)M$, and so
$h_{K_t}-h_M\le C\omega_t$.
This support difference is odd. The same estimate
therefore holds for its negative, proving
\begin{equation}\label{eq:fixed-distance}
 d_H(K_t,M)\asymp t^2.
\end{equation}

We finally check that rigid motions cannot remove this
quadratic displacement. Work again with the original
centered tetrahedron. Because $K_t$ contains its four
vertices and has diameter one,
\[
 h_{K_t}(u_{ij})=\frac12\quad(i\ne j).
\]
Let $Q_tM+a_t$ realize $\delta(K_t,M)$.
Since $K_t\to M$, the distance of these motions from the
set of symmetries of $M$ tends to zero. Indeed, translations
are bounded, and any convergent subsequence has a limiting
motion sending $M$ to itself. Composing with a symmetry
of $M$, we can therefore take the motions near the identity.
Their six support values differ from $1/2$ by at most
$\delta(K_t,M)$. Lemma~\ref{lem:normalization} gives
\[
 \norm{Q_t-I}+|a_t|\le C\delta(K_t,M).
\]
Together with the triangle inequality for $d_H$, this implies
$d_H(K_t,M)\le C'\delta(K_t,M)$. The reverse comparison
$\delta(K_t,M)\le d_H(K_t,M)$ is immediate. Thus
\begin{equation}\label{eq:quotient-distance}
 \delta(K_t,M)\asymp t^2.
\end{equation}
Equations~\eqref{eq:cubic} and~\eqref{eq:quotient-distance}
prove Theorem~\ref{thm:sharp}. If $p<3/2$, they also give
\[
 \frac{\vol(K_t)-V_M}{\delta(K_t,M)^p}
               \asymp t^{3-2p}\longrightarrow0,
\]
which proves the asserted sharpness.

\end{document}